\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,array,microtype,needspace}
\usepackage[letterpaper,left=.95in,right=.95in,top=.86in,bottom=.88in]{geometry}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\newcommand{\paperkeywords}{Total coloring, maximum degree six, independent transversals, Combinatorial Nullstellensatz, formal verification}
\newcommand{\artifact}[1]{\nolinkurl{#1}}
\newcommand{\claimhead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\tikzset{vx/.style={circle,fill=black,inner sep=1.55pt},lab/.style={font=\small},edge/.style={line width=.55pt}}
\hypersetup{
  pdftitle={Total eight-coloring of graphs of maximum degree at most six},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Mathematics -- Combinatorics (math.CO)},
  pdfkeywords={\paperkeywords}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\tc}{\chi^{\prime\prime}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\title{\bfseries Total eight-coloring of graphs\\of maximum degree at most six}
\author{Peiwei Wu\thanks{\href{https://orcid.org/0009-0008-3096-1669}{ORCID 0009-0008-3096-1669}.}\qquad
Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\nolinkurl{qianpeng@student.unimelb.edu.au}}.
\href{https://orcid.org/0009-0009-2486-2485}{ORCID 0009-0009-2486-2485}.}}
\date{Version 2.0.0, 6 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Every finite simple graph of maximum degree at most six admits a proper total coloring with at most eight colors. This proves the degree-six case of the Total Coloring Conjecture. The bound is attained by the complete bipartite graph \(K_{6,6}\) and the third power of the eleven-cycle. We construct four edge-disjoint matchings whose removal leaves a subcubic graph with compatible vertex marks. A coloring prescribed outside a five-clique can fail to extend, and different five-cliques can share exterior vertices. We use the marks to choose the exterior coloring jointly with the restoration of these cliques. A balanced orientation on the retained pairs determines where a release can take place. An independent transversal then allocates colors at shared vertices. Lean~4's default kernel replayed the exported proof of the ordinary total-coloring statement in an empty environment, and the independent Rust kernel Nanoda checked the same export.
\end{abstract}


\section{Introduction}\label{sec:intro}
A total coloring assigns colors to the vertices and edges of a graph. Adjacent vertices, incident vertex--edge pairs and distinct edges with a common endpoint must have different colors. Write \(\tc(G)\) for the least number of colors needed. The Total Coloring Conjecture of Behzad and Vizing~\cite{behzad,vizing} asserts that \(\tc(G)\leq\Delta(G)+2\) for finite simple graphs. Rosenfeld~\cite{rosenfeld} and Vijayaditya~\cite{vijaya} independently treated maximum degree three. Kostochka proved the bounds for maximum degrees four and five~\cite{kosto4,kostochka}.

At degree six, Chang, Jing, Wang and Wu~\cite{chang} obtained eight colors when the maximum average degree is less than \(23/5\). Zhu's preprint~\cite{zhu} treats maximal planar graphs of maximum degree at most six. A four-colorable host supplies a vertex coloring with which to complete a partial edge coloring~\cite{four}. For a general host this input may be absent. Moreover, after deleting a five-clique, even a valid total coloring of the remainder may forbid every completion on the clique. We prove the following unrestricted statement.

\begin{theorem}\label{thm:main}
Every finite simple graph \(G\) with \(\Delta(G)\leq6\) satisfies \(\tc(G)\leq8\).
\end{theorem}

For maximum degree exactly six, the bound in Theorem~\ref{thm:main} is \(\Delta(G)+2\). The sharper bounds in smaller degrees follow from the earlier results above. The theorem gives a common proof of the degree-six step in two all-degree results previously obtained in~\cite{projective,four}. In this paper \(K_5\)-free means that there is no five-clique as a subgraph. The exclusion of a \(K_5\) minor in the next corollary is a stronger hypothesis.

\begin{corollary}\label{cor:all}
Every finite simple projective-planar graph and every finite simple \(K_5\)-minor-free graph satisfies \(\tc(G)\leq\Delta(G)+2\).
\end{corollary}
\begin{proof}
Use the known bounds through degree five and Theorem~\ref{thm:main} at degree six. On the projective plane, Theorem~1.1 of Sanders and Zhao~\cite{sz} gives nine colors at degree seven, and Zhao~\cite{zhao} gives \(\Delta+2\) colors at degrees at least eight on surfaces of nonnegative Euler characteristic. For \(K_5\)-minor-free graphs, Yang and Wu~\cite{yw} give \(\Delta+2\) colors at every degree at least seven.
\end{proof}

\claimhead{Sharpness} In a seven-total-coloring of a six-regular graph each vertex and its six incident edges use all seven colors. For each color \(c\), the edges of color \(c\) therefore form a matching covering precisely the vertices whose point color is different from \(c\). In \(K_{6,6}\) this matching covers the same number of vertices on each side. Hence the two sides have equally many vertices of color \(c\). A positive count would give adjacent vertices of that color. This is impossible for every color used at a vertex.

In \(C_{11}^3\), vertices at cyclic distance at most three are adjacent. Three independent vertices would have three cyclic gaps of length at least four, whose sum exceeds eleven. Thus each point-color class has size at most two. Its size has the parity of eleven by the matching observation, so every color class would have size one. Seven colors cannot cover eleven vertices. For a toroidal embedding, take the quotient of the triangular lattice, with edge directions \(e_1,e_2,e_2-e_1\), by the kernel of \((a,b)\mapsto a+3b\bmod11\). The three edge differences in the quotient are \(1,3,2\). Theorem~\ref{thm:main} supplies the upper bound for both examples.

Section~\ref{sec:mark} constructs the four marked matchings. Sections~\ref{sec:roots}--\ref{sec:menus} extend them when no two-contact deletion root is present. Such a root forces its own five-clique. In Section~\ref{sec:cliques} we coordinate the colors around a family of these cliques and finish by induction on the number of vertices. An earlier version recorded the general theorem and its computational witnesses~\cite{initial}. Section~\ref{sec:verify} describes the end-to-end formalization of the general statement.

\Needspace{7\baselineskip}
\section{Unconditional marked decomposition}\label{sec:mark}
Write \(I=\{0,1,2,3\}\) for the four \emph{inner} colors and \(T\) for a disjoint set of four \emph{protected} colors. A \emph{marked decomposition} consists of four pairwise edge-disjoint matchings, one in each color of \(T\), and the spanning graph \(Q\) of the remaining edges. We require \(\Delta(Q)\leq3\). Every vertex in
\[
W=\{v\in V(G):d_Q(v)=3\}
\]
receives a protected vertex color absent from its incident matching edges, with adjacent vertices of~\(W\) receiving distinct colors. Call the matching edges \emph{retained} and the edges of~\(Q\) \emph{old}.

\begin{proposition}[Unconditional marked decomposition]\label{prop:mark}
Every finite simple graph \(G\) with \(\Delta(G)\leq6\) admits a marked decomposition.
\end{proposition}
\begin{proof}
We use the extremal partial edge-coloring construction of~\cite[Sections~2--5]{four}. Use six edge colors in a fixed order and designate the first four as protected. A \emph{scheme} consists of a proper partial coloring and, at each vertex, a different missing color reserved for each incident uncolored edge (a \emph{blank}). The degree bound supplies these reservations. Lexicographically maximize the number of colored edges and then the six ordered class sizes. The reservations \(a,b\) at the ends of a blank are distinct. Maximality forces its ends onto the same alternating \(a,b\)-path, which has even length. The path and the blank form the selected odd \emph{rim}. Among schemes with those ranks minimize the number of triangular rims.

No exterior edge of either palette color meets its rim. Distinct rims are edge-disjoint, and rims whose palettes meet are vertex-disjoint. A rotation moves the blank and alternates the palette colors on the remaining path. Retagging preserves the ranks and the selected unoriented rims~\cite[Sections~2--3]{planar}. A rim with one protected palette color is a \emph{single} and offers one protected mark at a chosen vertex. A rim with two offers two marks at consecutive vertices. We need at most one mark per vertex and an independent set of marked vertices in each protected color. We give the two changes needed to obtain these marks when five-cliques occur.

\claimhead{Simultaneous clean rotations} The two \emph{active} colors \(p,h\) are the colors of a proposed alternating exchange. At a site \(u\) on a rim with exactly one active color, reserve that color at \(u\). The rotation is \emph{clean} when the chord joining its two rim neighbors is absent or has neither active color after the simultaneous rotations.
Fix two active colors \(p,h\). In~\cite[Section~3]{four}, if every distance-two chord of a long rim carrying exactly one active color can be affected by the other active color, those chords form a companion rim on the same vertex set, and length at least seven is handled directly. At length five, the two rims are complementary Hamilton cycles \(R_1,R_2\) on the same five-clique~\(B\), with disjoint palettes. Choose any vertex \(u\in B\) and rotate both \(R_1\) and \(R_2\) so that each reserves its respective active color at~\(u\). Deleting~\(u\) from~\(R_1\) leaves a four-vertex path \(p_0p_1p_2p_3\) whose active-color matching is \(\{p_0p_1,p_2p_3\}\), while the middle edge \(p_1p_2\) carries the inactive color of~\(R_1\). In the complementary cycle~\(R_2\), the two neighbors of~\(u\) are precisely \(p_1\) and \(p_2\). Hence the chord \(p_1p_2\) between \(u\)'s neighbors in~\(R_2\) does not carry the active color of~\(R_1\). By symmetry, the chord between \(u\)'s neighbors in~\(R_1\) does not carry the active color of~\(R_2\). Thus both preparations are simultaneously clean. Because rims sharing an active color are vertex-disjoint, no other moving rim carrying either active color meets~\(B\), and distinct companion pairs are vertex-disjoint. Combining these rotations with~\cite[Section~3]{four} on all other rims yields simultaneous clean preparations and eliminates every triangular rim carrying a protected color.

\claimhead{Mixed contacts and spokes} In a minimal incompatible family, the conflict graph has one part for each single rim and one vertex for each site in that part. Two rims have a \emph{contact} at a common vertex. A genuine link joins sites of distinct rims sharing a protected color. The links in one full link direction are five edges of a single color forming a matching, called its \emph{spokes}. Each conflict incidence of a single pentagon is charged to one of the directions determined by its contacts and link colors as in~\cite[Sections~4--5]{four}. A total of more than twelve incidences forces counts \(5,5,3\), with each of the full directions reaching one target rim. Two full spoke directions with pentagonal targets are excluded by the augmentation of~\cite[Section~4]{four}. Two full contact directions with pentagonal targets would give three edge-disjoint five-cycles on five vertices. The mixed case has five contacts between complementary pentagons on a single five-clique \(B\), with disjoint palettes \(\{a,b\},\{c,d\}\), and five spokes of another color \(h\) to a disjoint pentagon \(R\) with palette \(\{a,b\}\).

Pick an edge \(yy'\) of \(R\), and let \(x,x'\) be its spoke mates on \(B\). Choose a Hamilton cycle \(C_1\) of \(B\) containing \(xx'\). Its complementary cycle is \(C_2\). The change in Figure~\ref{fig:augment} uses the following assignments.
\begin{itemize}
\item Color the four-edge path \(C_1-xx'\) alternately \(b,a,b,a\) (leaving \(a\) missing at~\(x\) and \(b\) missing at~\(x'\)), and leave \(xx'\) blank.
\item Color a four-edge path of~\(C_2\) alternately \(c,d,c,d\), leaving its fifth edge blank.
\item Color the path \(R-yy'\) alternately \(b,a,b,a\) from \(y\) to \(y'\), leaving \(a\) missing at \(y\) and \(b\) at \(y'\).
\item Recolor the spokes \(xy\) and \(x'y'\) with~\(a\) and~\(b\) respectively, keep the other three spokes colored~\(h\), and color~\(yy'\) with~\(h\).
\end{itemize}
No exterior edge at \(B\) used \(a,b,c,d\), and none at \(R\) used \(a,b\). Only the removed spokes used \(h\) at \(y,y'\). This proper coloring covers 18 of the 20 local edges in place of 17, contradicting maximality.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[edge,lab,scale=.91]
  \foreach \j in {0,...,4} {
    \coordinate (b\j) at ({126-72*\j}:1.14);
    \coordinate (r\j) at ({126-72*\j}:2.25);
  }
  \draw (r0)--(r1)--(r2)--(r3)--(r4)--cycle;
  \draw (b0)--(b1)--(b2)--(b3)--(b4)--cycle;
  \draw[densely dotted] (b0)--(b2)--(b4)--(b1)--(b3)--cycle;
  \foreach \j in {0,...,4} {\draw (b\j)--(r\j); \node[vx] at (b\j) {}; \node[vx] at (r\j) {};}
  \draw[line width=1.35pt] (b0)--(r0)--(r1)--(b1);
  \node[above left] at (r0) {\(y\)};
  \node[above right] at (r1) {\(y'\)};
  \node[left] at (b0) {\(x\)};
  \node[right] at (b1) {\(x'\)};
  \node[above] at (0,1.83) {\(h\)};
  \node[left] at (-.99,1.37) {\(a\)};
  \node[right] at (.99,1.37) {\(b\)};
\end{tikzpicture}
\caption{The five spokes join the outer pentagon \(R\) to \(B\). At \(B\) the inner pentagon and dotted star are complementary Hamilton cycles. The bold path shows the new colors on \(xy,yy',y'x'\). The edge \(xx'\) is left blank. The other three spokes retain \(h\). The order of the other three mates is immaterial.}\label{fig:augment}
\end{figure}

Thus whenever a pentagonal single has a unit of excess to charge, one full direction reaches a rim of length at least seven. In a union of \(r>0\) parts of the conflict graph, write \(N,e\) for the numbers of vertices and edges in their induced graph. The charging calculation of~\cite[Section~5]{four} now applies to this union and gives \(2e\le6N-18r\). The subcubic independent-transversal theorem~\cite[Theorem~7.4]{planar} applies since \(3N-e\ge9r\) for every such union. Its transversal extends to compatible marks by the Boolean extension used in~\cite[Section~4]{four}. With no single parts use the empty transversal. Keep the four protected matchings. At a vertex with \(b\) incident blanks, let \(j\le1\) of their reserved colors be protected. At least \(b-j\) of the two unprotected edge colors are missing, so \(d_Q\le b+2-(b-j)=2+j\le3\). Equality forces a protected mark absent from the retained edges. Keep these marks at the vertices of \(W\).
\end{proof}

\section{Minimum deletion and representative allocation}\label{sec:roots}
Fix a marked decomposition of a finite simple graph \(G\) with \(\Delta(G)\le6\), and put \(H=G-W\). Choose \(X\subseteq V(H)\) so that \(D=H-X\) is four-colorable, minimizing lexicographically
\[
 (|X|,\Phi(X)),\qquad \Phi(X)=|E(G[X])|+|E(X,W)|.
\]
Fix a proper vertex coloring of \(D\) from \(I\). Every \(x\in X\) sees all four colors in \(D\), since an absent color would let us restore \(x\). A \emph{contact} of a deletion vertex now means a neighbor in \(W\cup X\).

\begin{lemma}[Moving the deletion vacancy]\label{lem:contact}
Each \(x\in X\) has at most two contacts. If it has two, put \(S=W\cup(X\setminus\{x\})\). The component \(C_x\) of \(x\) in \(G-S\) is a five-clique. Each of its vertices has two neighbors in \(S\), and replacing \(x\) by any vertex of \(C_x\) preserves the optimum \((|X|,\Phi(X))\). In particular, if \(G\) is \(K_5\)-free, every deletion vertex has at most one contact.
\end{lemma}
\begin{proof}
There are at least four neighbors in \(D\), giving the first bound. With two contacts, \(x\) has exactly one neighbor of each inner color in \(D\). For a neighbor \(y\in D\), replace \(x\) in \(X\) by \(y\) and assign the old color of \(y\) to \(x\). The four-coloring is proper and the change in the contact count is \(d_S(y)-d_S(x)=d_S(y)-2\ge0\). In this new minimum-cardinality deletion set \(y\) also sees all four inner colors. Hence it has at least four neighbors in \(G-S\). Its degree is at most six, so \(d_S(y)=2\), \(d_{G-S}(y)=4\), and the contact count is unchanged. The frozen set \(S\) is the same at the next move. Induction along walks from \(x\) reaches every vertex of \(C_x\) and proves both the vacancy claim and four-regularity. A four-coloring of \(C_x\) could be combined with the unchanged coloring of the other components of \(G-S\), decreasing \(|X|\). Brooks' theorem~\cite{brooks} gives \(C_x=K_5\).
\end{proof}

Suppose now that every root \(x\in X\) has at most one contact. The components of \(G[X]\), called \emph{groups}, are singletons and isolated pairs. A paired root has no neighbor in \(W\). For an independent \(U\subseteq X\), let \(N_i(U)\) be its neighbors of color \(i\) in \(D\). Replacing \(U\) in \(X\) by \(N_i(U)\) and coloring \(U\) with \(i\) shows that \(|N_i(U)|\ge|U|\). Applied to two roots in different groups, this implies
\begin{equation}\label{eq:unique}
\parbox{0.84\linewidth}{An exterior site in \(D\) is never the unique neighbor of its point color at two roots belonging to different groups.}
\end{equation}

At a singleton request all four inner colors. For a pair \(xy\) whose bridge belongs to a protected matching, choose \(y\) as requester for all four colors. The color of \(xy\) will pass to \(x\), and \(y\) will take the protected color of its chosen exterior representative edge. We call moving an edge from its protected matching to the inner palette a \emph{release}. If \(xy\) is an old edge, split the four requests into disjoint pairs by Lemma~\ref{lem:menus}. For each \(i\), its requesters are independent, so the inequality above gives a matching of them to distinct vertices of color \(i\) in \(D\). Different colors use disjoint sets. In this way the groups receive disjoint sets of four representative sites. Representatives need not have degree one or be adjacent to only one group. At a singleton discard a retained candidate whose color equals the protected mark of its neighbor in \(W\), if present. At most one candidate is lost. The ordering in Section~\ref{sec:ordering} determines which representative edges are released.

\section{Signed endpoint preparation and online revelation}\label{sec:signed}
A root will receive an inner input on its released edge. At the middle of a released path it receives the exterior input first and later supplies the unused fourth hue to its mate. On an old adjacent pair we must color the edge between the two roots, which receives an inner hue. The following lemma accommodates all such edges at once.

Give each point of \(D\) its singleton inner restriction \(F(v)\), and put \(F(v)=\varnothing\) elsewhere. Adjacent singleton labels differ. The old load satisfies \(d_Q(v)+|F(v)|\le3\), and the roots have old degree at most two. Pad a shorter root to old degree two with new private neighbors, for the inner coloring only. At a root of an old pair one incidence is its mate edge. Form a multigraph \(\mathcal{T}\) on the external old neighbors. A root with no old mate gives a positive edge between its two old neighbors. An old path \(u-x-y-v\) through an adjacent pair gives a negative edge \(uv\). A negative loop is allowed and counts twice in the degree. Edges of \(Q\) with no root end are called white. Auxiliary vertices and edges are discarded at the end.

\begin{lemma}[Signed endpoint preparation]\label{lem:prep}
The white edges can be properly colored from \(I\) avoiding the endpoint restrictions. If \(L_v\) denotes the remaining palette, then \(|L_v|\ge d_{\mathcal{T}}(v)+1\). Call a component tight if equality holds at every site. In every tight tree component of \(\mathcal{T}\) with an edge, there is no assignment of pairs \(K_v\subseteq L_v\) transported unchanged along positive edges and complemented in \(I\) along negative edges.
\end{lemma}
\begin{proof}
\claimhead{Endpoint polynomial} In each tree with an edge pick two different leaves. Pad each designated leaf \(v\) with white private leaves up to old degree \(3-|F(v)|\). These two leaves of \(\mathcal{T}\) now have exactly two forbidden hues after white coloring. Use the numerical codes \(0,1,3,7\), whose six sums of two distinct codes are distinct. At each designated leaf \(v\) let \(s_v\) be the sum of its point restriction, if any, and its incident white edge hues. For each pair \(u,v\) of designated leaves require \(s_u-s_v\ne0\) if the connecting path has an even number of negative edges, and \(s_u+s_v-\sum I\ne0\) otherwise. Here the sum uses the numerical codes. These inequalities exclude precisely the unwanted equality or complementation of their pairs. The load bound gives the required list size after any white coloring.

We give the coefficient argument over the field of rational numbers, using the signed construction of~\cite{initial} and the endpoint arguments in~\cite{projective,triangle}. Write \(L_e\) for the coded list of a white edge. By the Combinatorial Nullstellensatz~\cite{alon}, it suffices to exhibit a nonzero coefficient of total degree equal to the degree of the polynomial with exponent \(a_e<|L_e|\) at every variable. For each nonconstant affine factor the fixed point labels do not enter its degree-one part. The constant loop case is treated separately below. Give the white variable at \(e=uv\) the codes of the colors in \(I\setminus(F(u)\cup F(v))\). Use the product of the ordinary pairwise differences at each white star and the displayed affine factors at the paired leaves. Write \(m(v)=d_{\mathcal{T}}(v)\), \(p(v)=1\) at a designated leaf and zero elsewhere, and \(w(v)\) for white degree. The number of incident linear factors of \(uv\) is at most
\[
       w(u)+w(v)-2+p(u)+p(v).
\]
The list size exceeds or equals this bound by at least \(m(u)-p(u)+m(v)-p(v)\). Form the graph on the variables by joining those appearing in a common nonconstant factor. If one variable in a component has strict surplus, order it first, then the others by increasing distance to it, breaking ties. The leading term of each factor charges its earliest variable. Every other variable loses at least one charge, so the product has a nonzero top-degree monomial with each exponent below the corresponding list size. Combinatorial Nullstellensatz~\cite{alon} colors the component.

\claimhead{Tight components} For a component left without strict surplus, identify the two designated leaves of each pair to a joint with two groups of white ports, of sizes one or two each. The other vertices are the ordinary white sites. The top-degree local factors at a joint with groups \(A,B\) are, up to an overall sign,
\(\Delta(A)\Delta(B)(\sum A\pm\sum B)\), with \(\Delta\) the Vandermonde product. A white loop at a joint was charged twice for the sum factor but appears at most once in it. A variable cancelling from the sum still meets the variables on its own sides via their difference factors. If both groups consist only of this loop, the difference case reduces to distinct endpoint point labels, since the original edge joins the two sites. The sum case forbids at most one value. These cases admit a coloring. A remaining loop gives strict surplus. Any white edge at an undesignated site of positive \(m(v)\) also has strict surplus. The surviving tight multigraph is loopless with minimum degree two, and its factors connect the ports at every vertex. An ordinary end of degree one would give strict surplus by the load bound and \(|F|\le1\).

\claimhead{Cycle and theta coefficients} Choose a cycle, allowing a digon of two parallel edges. Give its variables equal highest priority, then order exterior variables by distance in the factor graph to the cycle, breaking ties. Every exterior exponent is again below its list size. Keep the highest weighted part and factor out its fixed monomial, charging its powers to the corresponding variables. A coefficient in this part is a coefficient of the full polynomial at the chosen highest total degree. A cycle turn on \(x,y\) contributes \(x-y\) at an ordinary vertex, \(x\pm y\) between opposite groups, and \(x^2-y^2\) within a group. Thus a cyclic choice of first terms leaves every variable below its bound. A different choice can give the same exponents only if all turns reverse and all powers are equal.

At a sum joint give the ports on one side bit one, and give every other port bit zero. Give an edge weight one plus its two port bits modulo two. At equal powers the ratio of the two cyclic signs is \((-1)\) to the sum of the edge weights. Each ordinary difference gives a minus sign, and an opposite-group passage at a sum joint toggles it. Mixed powers or a cycle of even total weight therefore give a bounded nonzero coefficient. A theta contains a cycle of even weight because two of its three paths have equal weight. A remaining component has only bridges and cycle blocks. This follows by taking an ear of a cycle in any two-connected block more complicated than a cycle. \par\smallskip\noindent\textit{An end block.} If the component has more than one block, take an end cycle and include one further edge \(z\) at its attachment in the core. Every other cycle site has power one. A same-group turn of power two at the attachment already works. At an ordinary attachment the coefficient linear in \(z\) in the three-port Vandermonde is, up to sign, \(x^2-y^2\), giving mixed powers. At an opposite-group attachment put \(z\) in the group of \(x\). The coefficient linear in \(z\) of \((x-z)(x+z\pm y)\) is \(\mp y\). The remaining path of differences or sums has a unique choice of terms giving exponent one at every cycle variable after multiplication by \(y\). The \(z\) exponent uses just one of its two local charges. Other incidences contribute only fixed powers. This supplies a bounded coefficient also for a leaf digon.

\claimhead{A single cycle} It remains to color a component consisting of one cycle of two-variable constraints. At a link the forbidden correspondence on two-element lists is a partial matching. A list of size at least three or an imperfect correspondence allows greedy completion around the cycle, starting at an unpaired value in the latter case. If all links are perfect, all lists are the same pair. Indeed ordinary links forbid equality. At a difference joint with distinct point labels equality of the two forbidden pairs permits at most one ordered pair and hence is imperfect. A difference joint with equal labels forbids equal edge hues. A sum joint with equal labels cannot forbid complementarity. With unequal labels it can be perfect only on the common pair of the other two hues, where it forbids unequal edge hues. At every white edge the two omitted hues are its distinct singleton endpoint labels. On going around the cycle the omitted label thus changes on each edge and at every sum joint, and nowhere else. The cycle length plus the number of sum joints is even. The number of required changes of edge hue is the length minus that same number, also even. A consistent coloring follows. Restrict the coloring to the original white edges. At a designated leaf where a padded white edge is removed the available palette gains a color, so tightness there is lost. A tight tree that remains has the same two incompatible leaf restrictions. The auxiliary old incidences at roots may be retained until revelation is complete and then discarded.
\end{proof}

\begin{lemma}[Signed revelation]\label{lem:online}
Starting with Lemma~\ref{lem:prep}, the edges of \(\mathcal{T}\) can be processed in any order. A positive edge receives one arbitrary input \(h\). Its two half-edge colors are distinct and avoid \(h\). A negative edge receives both arbitrary inputs \(h,k\) simultaneously. Its two half-edge colors \(a,b\) avoid \(h,k\), respectively, and satisfy \(\{h,a\}\cup\{k,b\}\ne I\). At a loop also \(a\ne b\). All half-edge colors at a site are distinct. Choices can be made irrevocably as inputs are supplied.
\end{lemma}
\begin{proof}
Maintain \(|L_v|\ge d_{\mathcal{T}}(v)+1\), and allow each nontrivial component if it contains a cycle, has surplus at some site, or is a tree with no coherent transported pair as in Lemma~\ref{lem:prep}. A surplus is measured against \(d_{\mathcal{T}}+1\). When processing a bridge, consider one of its sides at \(u\). If the side is a single vertex, is cyclic or had surplus before the deletion, use all of \(L_u\) as acceptable. Otherwise it is a nontrivial tree with previously tight lists. A leaf other than \(u\) fixes the only candidate for a coherent pair at the leaf. Transport it throughout the side. If some old list fails to contain the prescribed pair use \(L_u\). Otherwise restrict the acceptable colors at \(u\) to its prescribed pair. Removing any one of these colors destroys coherence on the surviving side. At both ends there are at least two acceptable colors before deleting their input. Positive processing can fail only for equal acceptable pairs containing \(h\). Negative processing can fail only for complementary acceptable pairs containing their respective inputs. When an end has two choices left, varying it avoids the one offending pair. In a failure each acceptable two-set comes from a tight singleton side or from a forced coherent assignment. The two assignments would have been coherent on the original tight tree, a contradiction.

A nonbridge between distinct sites has two lists of size at least three. If a cycle or surplus survives, choose any legal combination. Varying one end avoids at most one additional forbidden choice. In a tight unicyclic component with a leaf, that leaf pins the prospective coherent assignment on the tree left after deleting the edge. If it fits all old palettes, remove a member of its prescribed pair at one endpoint other than its input. Finish at the other end, where at least two choices are available before the one additional exclusion. If the component has no leaf, it is a cycle. At its two incident triples \(A,B\) choose legal \(a,b\) leaving \(A-\{a\}\) and \(B-\{b\}\) different after transport along the remaining path. This finite fact follows by checking the four triples, four inputs and two path signs. For each pair of triples and inputs, iterate over \(a\in A-\{h\}, b\in B-\{k\}\), keep the positive or negative local predicate above, then test the two remaining pairs. There are 640 instances, with \(h=k\) in the positive case. In detail there are \(4^2\) ordered pairs of missing colors, two path parities and \(4+16\) allowed input/sign combinations. The kernel checks this predicate in \artifact{ReleaseTransfers.signedCycleMove}.

At a negative loop, if the inputs agree, choose two distinct other colors. If they differ, take \(a=k\) or \(b=h\), at least one of which is available, and choose the other color consistently. If deleting the loop leaves a nontrivial tight tree, its other leaf pins its possible coherent assignment. The loop site then had degree three and all four hues. If the prescribed pair there needs breaking and \(h=k\), choose two legal distinct colors meeting that pair. If \(h\ne k\) choose \(a=k,b=h\) when one meets it. Otherwise choose \(a=k\) and \(b\) in the pair. These choices prevent coherence. For each negative edge a hue outside \(\{h,a,k,b\}\) now colors the old edge between the roots. Deletion of the processed edge and of the used colors preserves the invariant.
\end{proof}

\section{Old-pair menus, stalled ordering, and leaf-cycle seeds}\label{sec:menus}
Fix the involution \(f=(0\,1)(2\,3)\) on \(I\). An old pair \(xy\) has at most one exterior old neighbor at each end. If the two exterior labels are different, allocate two targets to each endpoint, excluding its own exterior label. This can also be done when at most one exterior old incidence exists. At a common label \(i\), allocate \(\{i,j\}\) to one endpoint \(y\) and the two remaining labels to \(x\). Only \(y\) can receive its own old site as a representative. We now specify the orientation and \(j\) before forming the four Hall matchings.

In the order of the four protected edge colors, write at each end the labels reached by its retained edges into \(D\), recording a missing position by a blank. Each of the three labels other than \(i\) appears since each has a neighbor in \(D\) and the sole exterior old neighbor has label \(i\). A label different from \(i\) has a unique neighbor at an end precisely when it occurs once in that row. The exterior old neighbor is unique of color \(i\) precisely when \(i\) is absent from the row.

For an orientation and \(j\ne i\), define \(\Theta(x,y,j)\) by scanning the four protected positions. When the \(y\)-entry is \(j\) and the \(x\)-entry is \(k\in I-\{i,j\}\), insert the remaining label \(\ell\in I-\{i,j,k\}\). The following finite lemma will select our representatives.
\begin{lemma}\label{lem:menus}
For every ordered pair of valid rows with common exterior label \(i\), there exist an orientation \((x,y)\) and a label \(j\ne i\). They may be chosen by the first rule below having a witness among the two orientations and the three labels.
\begin{enumerate}
\item Choose an orientation and \(j\) making \(\Theta\) empty.
\item Choose an orientation and \(j\) for which the exterior old neighbor at \(x\) is unique and each \(\ell\in\Theta\) is unique at \(x\).
\item For any prescribed \(h\ne i\), choose an orientation and \(j\) for which \(\Theta=\{h\}\), that neighbor is unique at \(x\), and the exterior old neighbor is nonunique at \(x\).
\end{enumerate}
\end{lemma}
\begin{proof}
Normalize \(i=3\), with blank encoded by 4. The valid words of length four over \(0,\ldots,4\) must contain \(0,1,2\). Inclusion--exclusion gives \(5^4-3\cdot4^4+3\cdot3^4-2^4=84\) words. Test the two orientations and three choices of \(j\) for each ordered pair of words, with \(\Theta\) computed as above. The respective counts are \(5856,1152,48\), summing to \(84^2\). More explicitly, discard a pair if one of its six sets is empty, then if one of the rows omits 3 and all labels in the corresponding \(\Theta\) occur once. On each remaining pair the singletons \(\Theta\) whose sole entry occurs once and whose row also contains 3 cover all three other labels. This is also a direct enumeration procedure on four entries per row. In rule 3 use \(h=f(i)\).
\end{proof}

\subsection{Stalled ordering}\label{sec:ordering}
Apply Lemma~\ref{lem:prep} with the groups fixed. A candidate is \emph{ready} when no unfinished root has an old incidence at its site. Otherwise it is blocked. Ready candidates are retained edges. A ready site can supply a hue left after its white and old colors. The site loses at most \(d_{\mathcal T}(v)\) colors in addition to its white restrictions. A singleton or retained pair starts when it has a ready site. The requesting root receives the protected color of the edge to that site. Give the released edge its available inner hue. Lemma~\ref{lem:online} colors the two old incidences at that root. At a retained pair use the fourth inner hue still missing at its requesting end for the internal released edge and process its mate. An old pair starts when its two ends have ready candidates of different protected colors. Assign these colors to the points, release the two edges at the ready sites, and process the negative edge with the two resulting inputs. All point constraints hold by Lemma~\ref{lem:contact} and the singleton exclusions.

Suppose the ordering stalls with \(s\) singletons, \(t\) retained pairs and \(p\) old pairs. The number of different blocked sites is at least \(3s+4t+2p\). Three ready sites of an old pair would give two different protected colors at one end and at least one at the other. There are at most \(2s+4t+2p\) exterior old incidences from the unfinished roots. Thus \(s=0\) and equality holds. Every unfinished exterior old incidence meets a different blocked site. The remaining signed edges in \(\mathcal T\) are isolated edges with distinct terminals. At these terminals fix two-element available palettes. Choose them different at the ends of a positive edge and noncomplementary at the ends of a negative edge. This is possible by the invariant in Lemma~\ref{lem:online}. For two tight terminals the prohibited relation is absent and a palette of size at least three gives a choice. Padding with unused private old incidences cannot cause an equality case since the dummy terminals are not candidate sites.

An old incidence at a blocked candidate gives an arc on groups from the old donor to the requester. An incidence where the selected edge itself would be the requester's old edge is \emph{invalid}. Remove its loop. Before removals the indegree and outdegree are equal, four at a retained pair and two at an old pair. Deleting loops preserves balance. At a retained pair at least two blocked representatives are retained, and at an old pair at most one representative can be invalid by the allocation in Section~\ref{sec:menus}. Thus every remaining group has positive balanced degrees. Every weak component is strongly connected, since an acyclic condensation with balanced degrees has no arcs.

At an old group we can select any valid incoming arc. If its two blocked sites are at one end, the other end has two ready representatives of different protected colors. If the ends each have one blocked site, their two ready colors were equal, and the selected valid option has protected color different from this common ready color. In either case choose a ready representative at the mate having a different protected color and fix an available inner input \(g\) there. The choice can depend on the incoming arc. Each group has private candidates.

\subsection{The two-state transfers}
On a prospective simple directed group cycle, each arc supplies one of the two hues of the old donor's terminal palette. For a fixed incoming and outgoing arc at a group, the relation consists of the choices directly realizable by its old edges and releases. All its rows are nonempty. A cyclic composition of row-nonempty relations between two-element sets can lack a fixed point only if every factor is a bijection. Indeed, in a fixed-point-free product the two starting states must have disjoint nonempty images at every stage. A common image would have a common final descendant. All intermediate images therefore are distinct singletons.

Write \(D_0\) for the input two-color palette on the incoming arc. At an old pair let \(A,B\) be the external terminal palettes at the receiving root and its mate, with \(A\ne I-B\). For incoming \(h\) and mate input \(g\), choose
\[
 a\in A-\{h\},\qquad b\in B-\{g\},\qquad \{h,a,g,b\}\ne I .
\]
Such choices exist, since the only failure would force complementary pairs containing their respective inputs. For \(h\in D_0\) and fixed \(g\), each legal \((a,b)\) gives the following outgoing offer.
\[
\begin{array}{c|c|c}
\text{transition}&\text{outgoing terminal}&\text{singleton offer}\\ \hline
\text{straight}&\text{receiving root}&A\setminus\{a\}\\
\text{cross}&\text{mate}&B\setminus\{b\}
\end{array}
\]
A cross is never a bijection. When \(g\in B\) the offer is constant. Otherwise if \(h\notin A\), either offer on \(B\) works, varying \(a\) if necessary. If both incoming hues lie in \(A\), the pair \(\{h,a\}=A\) makes their rows identical.

A straight transition transmits \(h\) whenever \(h\in A\). If its input palette \(D_0\) and \(A\) are disjoint it cannot be a bijection. For \(g\notin B\) either offer is possible whenever \(h\notin A\). For \(g\in B\) the only extra restriction is \(\{h,a\}\ne I-B\). For both inputs outside \(A\) to have distinct forced offers, the one pair \(I-B\) would have to forbid two different choices, one involving each input and an element of \(A\), which is impossible. Thus in a bijection either \(D_0=A\), or there are four distinct hues \(u,v,w,t\) with
\begin{equation}\label{eq:change}
 D_0=\{u,v\},\qquad A=\{u,w\},\qquad B=\{u,t\},\qquad g\in B .
\end{equation}
Indeed the common hue \(u\) transmits, and forcing the other output \(w\) at input \(v\) forbids the old choice \(w\), requiring \(I-B=\{v,w\}\). In particular if both exterior old terminals have common point label \(i\), every changing straight bijection removes precisely \(i=v\) from the incoming palette. Neither \(A\) nor \(B\) contains \(i\).

At a retained group the requesting end \(y\) receives \(h\), colors its two old incidences, then supplies the fourth hue \(k\) to its mate \(x\) on \(yx\). For different old terminal pairs \(A,B\) at \(y\), the possible \((h,k)\) are exactly the opposite sides of a bipartition of \(I\). If \(A,B\) are disjoint take \(A\mid B\). Otherwise take \((A\cup B)\mid(I-(A\cup B))\). In both cases this follows by assigning the two colors outside \(\{h,k\}\) to the two old ends. For any ordinary root with different palettes \(C,E\), each input admits two distinct old colors avoiding it, one from each palette. Some input gives both offers at \(C\). Use the hue outside \(C\cup E\) if they meet or a member of \(E\) if they are disjoint. Hence a transition at a retained group exiting at \(x\) is nonbijective. If its two incoming hues lie on the same side at \(y\), their possible \(k\)'s coincide. Otherwise their possible \(k\)'s together cover \(I\), and some \(k\) allows both offers. A transition exiting at \(y\) always has nonempty rows, with \(x\) completed from the missing hue.

Any fixed point on a simple cycle gives simultaneous actual colors there, by choosing the witnessing local old hues at each group. Each fixed witness also supplies all off-cycle offers. Starting with this cycle, grow along outgoing arcs to every remaining group of the strongly connected component. Every new group receives a known hue and its local choices have nonempty rows. Its mate uses its private ready site when required. Distinct sites across candidates and the distinct old terminals from the equality count ensure all chosen colors fit simultaneously. We call such a cycle a \emph{seed}.

\subsection{Finding a seed on a leaf cycle}\label{sec:leaf}
If a component contains a retained pair, choose a simple directed cycle through an outgoing arc of its nonrequesting end. Both such arcs are valid. The nonbijective transition gives a seed. If both blocked entrants of an old group are at the same end, choose a simple directed cycle through its mate's outgoing arc. This arc too is valid and the transition is a cross. Thus in a component still requiring a seed all groups are old. Each end has one blocked option and the two ready options have the same protected color. An end is \emph{active} if its blocked option is valid. At an inactive end its own exterior old incidence was the invalid loop. Every active end has one valid incoming and one outgoing arc. Following straight transitions partitions the active ends into directed cycles. No same-end loop is valid. Two-cycles always close, either on a hue in both terminal palettes or by the disjoint-palette test above.

If a straight cycle visits a group twice, a shortest segment between two occurrences of any repeated group gives a simple directed group cycle with a cross at its closure. Otherwise form the multigraph \(M\) on the straight cycles, joining two when they contain opposite ends of the same group. It is connected for the component under consideration. If \(M\) contains a cycle, there is a simple directed group cycle with a cross. For a shortest cycle of length at least three traverse each directed straight cycle between its two joining groups, and switch at the joins. A repeated internal group would give a chord or a parallel edge of the chosen shortest cycle. For a digon between two straight cycles, choose two joining groups consecutive among their shared groups on the first cycle. The intervening directed segment has no other shared group and splices with the directed return on the other cycle. Thus it suffices to find a seed when \(M\) is a tree and each straight cycle has length at least three.

If \(y\) is an inactive mate, its group has common exterior label \(i\) and \(y\) was allocated \(\{i,j\}\), since all other allocations exclude an invalid choice. Its blocked choice of label \(i\) is its own old site. Its ready choice has label \(j\). At the active mate \(x\), the ready representative is reached in the same protected color as this ready choice. Its point label \(k\) lies in \(I-\{i,j\}\). Thus the blocked site feeding \(x\) has label in \(\Theta(x,y,j)\). By Lemma~\ref{lem:menus}, rule 1 is impossible and the feeding site is unique of its label at \(x\). Under rule 2 the outgoing old site is also unique at \(x\). Under rule 3 the incoming site has label \(f(i)\).

Suppose first that \(M\) has just one vertex. All mates are inactive. By~\eqref{eq:unique} a rule-2 group cannot feed the next unique neighbor, so all groups use rule 3. Their exterior labels lie in a single two-cycle of \(f\). For a tree with at least two vertices take a leaf straight cycle. Write its endpoints, in cyclic order, as \(x,r_1,\ldots,r_k\), \(k\ge2\), where only the mate of \(x\) is active. All these groups are distinct. Let \(c\) be the point label at the exterior old site of \(x\). That site is unique at \(r_1\), so it is nonunique at \(x\) by~\eqref{eq:unique}. Since \(x\) has its mate as a neighbor, it has at most five neighbors in \(D\), representing all four hues. Consequently \(c\) is the \emph{only} label repeated there. For \(1\le j<k\), group \(r_j\) feeds a unique site at \(r_{j+1}\) and must use rule 3. The successive exterior labels there alternate between \(f(c)\) and \(c\). If the last group uses rule 3 this continues through \(r_k\). If it uses rule 2, its outgoing site is unique at \(r_k\). Its label must then be repeated at its recipient \(x\), so equals \(c\). In both the single-cycle and the leaf case, every exterior site on the chosen cycle has point label in a common two-element set \(S\). All its groups except possibly the joining group have equal labels at their two old terminals and this common label belongs to \(S\).

Suppose that the composition on the chosen straight cycle has no fixed point. All factors are bijections. Every one fixes the hues common to its incoming and outgoing palettes. At every nonjoining group, a change can remove only a hue of \(S\), by~\eqref{eq:change}. Start immediately after the joining group, or at any terminal if there is none. Its two-element palette contains a hue outside \(S\), because its point label in \(S\) is forbidden. That hue persists through every nonjoining group and each of their bijections fixes it. At the possible joining group it belongs to both the input palette just reached and the output palette where we started. The straight bijection fixes it there too. This gives a fixed point, and hence a seed.

\begin{proposition}\label{prop:cliquefree}
Every finite simple five-clique-free graph of maximum degree at most six admits a total coloring with at most eight colors.
\end{proposition}
\begin{proof}
Use Proposition~\ref{prop:mark}, Lemma~\ref{lem:contact}, the representative allocations of Section~\ref{sec:menus}, and the two preceding sections. Every unfinished component has a seed. Earlier groups were processed by Lemma~\ref{lem:online}. The retained protected edges and the old or released inner edges are proper within each palette. The chosen point colors avoid all incident edges of their color. At a pair the protected point colors differ by construction, and at a singleton the only possible adjacent marked point was respected. Distinct groups have no adjacent roots. This checks all total-color constraints.
\end{proof}

\Needspace{10\baselineskip}
\section{Unconditional clique reductions}\label{sec:cliques}
\begin{lemma}[Unconditional six-clique restoration]\label{lem:ksix}
Let \(C\) be a six-clique in a finite simple graph \(G\) with \(\Delta(G)\leq6\). Every total eight-coloring of \(G-V(C)\) extends to~\(G\).
\end{lemma}
\begin{proof}
Number the clique sites \(0,\ldots,5\). Each has at most one edge to the exterior, called a \emph{port}. If an exterior vertex has \(r\) ports, its point and its colored exterior edges use at most \(7-r\) colors. Assign its \(r\) ports distinct colors from the at least \(r+1\) available. Let \(p_i\) be the port color and \(q_i\ne p_i\) the exterior point color. An unused site may be given an artificial pair of distinct colors.

First prescribe distinct clique point colors \(a_i\ne p_i\). Put \(s_j=|\{i:j\in\{a_i,p_i\}\}|\), and let \(o\) count the odd \(s_j\). The edges of color \(j\) must form a matching on \(6-s_j\) sites. Consequently, a necessary condition for coloring all fifteen internal edges is
\[
  \sum_{j=0}^{7}\left\lfloor(6-s_j)/2\right\rfloor
       =18-o/2\ \ge15 .
\]
Here \(\sum_j s_j=12\). For this six-clique boundary the condition is sufficient~\cite[Lemma~5.1]{surface}. Normalize \(a_i=i\). The 187 positive witness orbits give explicit edge colorings for 115,817 ordered tuples, and each of the other 1,832 tuples violates the capacity bound. These two numbers sum to \(7^6=117,649\).

Choose the \(a_i\) to avoid \emph{both} \(p_i\) and \(q_i\). Each site permits six colors. Write \(O\) for the colors of odd multiplicity among the \(p_i\). The set of odd \(s_j\) is the symmetric difference of \(O\) and \(\{a_i\}\). Failure therefore requires \(o=8\), \(|O|=2\), and \(\{a_i\}\) equal to the complement of \(O\). Whenever some site permits a member of \(O\) in this case, choose it first and pick the remaining five distinct colors greedily. The only obstruction is that all forbidden pairs \(\{p_i,q_i\}\) equal \(O\). If any port is artificial, choose its pair to differ from that at another site. Otherwise recolor one port with a color \(c\) unused at its exterior vertex. The point and at most six incident edges occupied at most seven colors, including both members of \(O\), so \(c\notin O\). The new odd set contains \(c\), and any of the five unchanged sites permits \(c\). Choosing the point colors again and using the capacity test completes the extension, including when exterior vertices are shared.
\end{proof}

\begin{lemma}[Elimination of overlapping five-cliques, shared neighbors, and low-degree neighbors]\label{lem:k5-structure}
In a minimum-order counterexample \(G\) to Theorem~\ref{thm:main}, \(G\) is \(K_6\)-free, all five-cliques in~\(G\) are pairwise vertex-disjoint, and every five-clique~\(K\) in~\(G\) has five degree-six vertices and ten distinct neighbors outside \(K\), each of degree six in \(G\).
\end{lemma}
\begin{proof}
A seven-clique is a component. Its cyclic seven-coloring on \(\mathbb Z/7\) is \(c(i)=2i\) and \(c(ij)=i+j\). Lemma~\ref{lem:ksix} and minimality exclude every six-clique.

For a five-clique \(K\), call its vertices \emph{stations}. A port joins a station to an exterior endpoint \(u\). Let \(r_u\) count these ports, let \(q_u\) be its point color, and let \(L_u\) be the exact set of colors absent from \(u\) and its colored incident edges in \(G-K\). Then \(q_u\notin L_u\) and
\[
  |L_u|=7-d_{G-K}(u)\ge r_u+1 .
\]
A port assignment chooses from these lists, injectively at each exterior endpoint and at each station. A two-port station is \emph{rigid} if every proper port assignment gives it the same unordered color pair. When all endpoints are private to their ports, this is equivalent to the two endpoint lists being the same two-element set.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[edge,lab,x=.8cm,y=.65cm]
\begin{scope}
 \node[vx,label=left:{$s$}] (s) at (0,0) {};
 \foreach \n/\y/\t in {1/1.55/{a_1},2/.78/{a_2},3/0/{b_3},4/-.78/{b_4},5/-1.55/{b_5}} {
   \node[vx,label=right:{$\t$}] (a\n) at (2,\y) {}; \draw (s)--(a\n); }
 \node[below] at (1,-1.9) {(a) One shared endpoint};
\end{scope}
\begin{scope}[shift={(5.65,0)}]
 \node[vx,label=left:{$s'$}] (d) at (0,0) {};
 \foreach \n/\y in {1/1.65,2/1.1,3/.55,4/-.55,5/-1.1,6/-1.65} {
   \node[vx] (v\n) at (1.65,\y) {}; \draw (d)--(v\n); }
 \node[vx,label=below:{$w$}] (w) at (2.75,0) {};
 \node[vx,label=right:{$x$}] (x) at (3.8,.83) {};
 \node[vx,label=right:{$y$}] (y) at (3.8,-.83) {};
 \draw[dashed] (x)--(w)--(y);
 \node[below] at (1.9,-1.9) {(b) A low-degree private endpoint};
\end{scope}
\end{tikzpicture}
\caption{The two smaller graphs used in Lemma~\ref{lem:k5-structure}. Solid spokes go to a new center. In (a), \(a_1,a_2\) are the private mates at the shared stations. In (b), the six spoke endpoints are outside \(S,B\). Each dashed adjacency is retained if already present and added otherwise.}\label{fig:replacement}
\end{figure}

For example, give each station two private exterior neighbors, one of point color 2 and the other of point color 3, both with list \(\{0,1\}\). Every station must use 0 and 1 on its ports. Its point can use none of \(0,1,2,3\), leaving four colors for five mutually adjacent points. One can realize these lists by five-leaf exterior stars, using the five colors in \(\{2,\ldots,7\}\setminus\{q_u\}\) on the edges at \(u\) and color 0 on their leaves. On the same graph another exterior coloring gives every center color 2 and its edges colors \(3,\ldots,7\). The clique then uses 0 and 1 on its ports and the cyclic five-total-coloring on colors \(3,\ldots,7\) internally. This is why we need control of the exterior coloring in the induction.

The finite classification~\cite{initial} uses simultaneous permutations of the eight colors, permutations of the five stations, and renamings of the exterior vertices preserving incidences, point colors and exact lists. With two unlabeled ports at each full station these operations also account for their interchange. There are 38,573 orbits that refuse extension of the given exterior coloring. Of these, 857 have five rigid stations and ten private endpoints, 37,714 have four rigid stations and ten private endpoints, and two have a single exterior endpoint common to two stations. In particular every boundary having a station of degree at most five, an exterior vertex touching at least three stations, or two distinct shared exterior vertices extends. For the finite test and its completeness check see Section~\ref{sec:census}.

If two distinct five-cliques shared a vertex~\(v\), then \(d_G(v)\leq6\) bounds their union to at most seven vertices, so they share at least three vertices. Any vertex in one clique outside the other then touches at least three sites of the second clique, forcing direct extension. Hence all five-cliques in~\(G\) are pairwise vertex-disjoint.

In the one-shared-endpoint case denote by \(a_1,a_2\) the other, private endpoints at its two stations. Choose one endpoint \(b_i\) from each of the three remaining stations. Delete \(K\) and join a new center to those five distinct endpoints (Figure~\ref{fig:replacement}). This removes four vertices overall, and each chosen neighbor regains only one incident edge. In either refused orbit at least four of these five lists coincide as a two-element set, for every permitted choice. At the new center the five spokes would have to receive distinct colors. The induction hypothesis thus supplies an exterior coloring whose restriction extends across \(K\).

Suppose now that all endpoints are private and that \(w\), at station \(S\), has degree at most five. Choose a different station \(B\), with endpoints \(x,y\), such that \(w\) is adjacent to at most one of \(x,y\). This choice is possible before any coloring is chosen, since \(w\) has at most four neighbors in \(G-K\), whereas the other four stations have eight distinct endpoints. Delete \(K\), add a new center joined to the six endpoints of the three stations outside \(\{S,B\}\), and add each of \(wx,wy\) that is absent. The graph is simple and has four fewer vertices. The degree of \(w\) after deletion is at most four and increases by at most two. Each other endpoint receives at most one new edge. Color this smaller graph by induction and restrict the coloring to \(G-K\).

Now suppose that restriction still refuses. Since \(|L_w|\ge3\), station \(S\) is nonrigid, and the classification forces the other four stations to be rigid, including \(B\). Write \(E_B=L_x=L_y\). If both \(wx,wy\) were new, their two distinct colors belong to \(L_w\cap E_B\), and the six spokes have distinct representatives from their six endpoint lists. Over all 225,200 eligible \((w,B)\) positions in the frozen failure census these two conditions never hold together. If only \(wy\) was new, let \(c\) be its color before restriction. The projection has removed \(wy\), and \(c\in L_w\cap L_y=L_w\cap L_x\). Recolor the existing \(wx\) with \(c\). Its former color enters \(L_x\) while \(c\) leaves, and \(L_y\) is unchanged. Now \(B\) as well as \(S\) is nonrigid, so the boundary extends.
\end{proof}

\begin{proposition}[Simultaneous restoration]\label{prop:simultaneous}
Let \(G\) be a minimum-order counterexample to Theorem~\ref{thm:main} with a marked decomposition and an optimal deletion set \(X\). Take a maximal independent set \(M\) in the graph induced by its two-contact roots, and let \(\mathcal B=\{C_x:x\in M\}\) be the cliques of Lemma~\ref{lem:contact}. These cliques are pairwise nonadjacent. The original four protected matchings saturate each of the five \emph{stations of each clique}. Each clique has ten distinct exterior endpoints in \(W\cup(X\setminus M)\). Different cliques may use the same exterior endpoint.

Let \(\mathcal P\) be the multigraph on \(\mathcal B\) in which a retained pair with both ends on the boundary contributes one edge. Its half-edges identify the two actual ports, including at a loop. From the original incidences and matching colors one can orient \(\mathcal P\) and select one station \(f_B\) per clique. For these choices there is a signed preparation of \(G-\bigcup_{B\in\mathcal B}E(B)\) releasing neither port at any \(f_B\). All cliques can then be restored to a proper total coloring of \(G\) with at most eight colors. The prepared colors of vertices outside the cliques and of exterior nonport edges are preserved. Port colors and temporary clique point colors may be chosen anew in the restoration.
\end{proposition}
\begin{proof}
After establishing the geometric properties of the ports, we orient the retained pairs, choose all the stations \(f_B\), make one signed preparation, restore the cliques with at most two incoming requests together, and restore the others successively. To prove that the first two choices are possible, we characterize the stations that work for \emph{every} subsequent preparation. The two finite selection claims below only use data available before that preparation.

\smallskip\noindent\emph{Step~1. Puncture invariants and private retained-pair ends.}
Let \(R\) be the set of two-contact roots and \(X_0=X\setminus M\). For \(x\in R\), the four other points of \(C_x\) are in \(D\), and every neighbor outside \(C_x\) of a point of \(C_x\) is in \(W\cup(X\setminus\{x\})\). All five stations lie outside \(W\) and have degree six. Thus \(d_Q\le2\) at a station, while the four matchings supply at most four incident edges. It follows that \(d_Q=2\) there and each matching supplies one edge. An ordinary exterior endpoint in \(W\) instead has \(d_Q=3\) and at most three matching edges. Lemma~\ref{lem:k5-structure} makes distinct cliques disjoint and their ten exterior endpoints distinct within each clique. Each \(C_x\) contains just one root of \(X\), so an edge between \(C_x,C_y\) for \(x\ne y\) can only be \(xy\). Independence of \(M\) now makes the selected cliques nonadjacent. Every root of \(R\setminus M\) has a neighbor in \(M\) by maximality, so every root in \(X_0\) has at most one contact in \(W\cup X_0\).

Consider a retained pair \(zz'\) in \(X_0\) with bridge color \(k\), and an edge \(zv\) from \(z\) to a station of \(B\in\mathcal B\). Move the deletion vacancy of \(B\) to \(v\). Lemma~\ref{lem:contact} preserves both coordinates of the optimum. Then \(z\) has contacts \(z'\) and \(v\), so it belongs to a five-clique of its own. This clique is disjoint from each selected clique by Lemma~\ref{lem:k5-structure} and \(z\in X_0\). Its four neighbors of \(z\), together with \(z'\) and \(v\), use all six incidences. Thus \(zv\) is the only port at \(z\) in the entire selected family. Also \(z\notin W\), so \(d_Q(z)=2\) and all four matching colors occur there. This proves the extra saturation and privacy asserted for \emph{these retained-pair ends}.

In a pair with only one boundary end, make that end the nonrequester. A pair with two boundary ends gives an edge of \(\mathcal P\), labeled by \(k\) and possibly a loop. Each half-edge uses a distinct port, so \(d_{\mathcal P}(B)\le10\). For an orientation, let \(H_B,N_B\) be the incoming (requesting) and outgoing (nonrequesting) half-edges and write \(h_B=|H_B|,\ n_B=|N_B|\). Let \(U_B\) be the remaining ordinary ports. In the early menus a \emph{normal} port means any port outside \(H_B\), including a port in \(N_B\). For each port \(j\) let \(O_j\) be its original matching color or \(\ast\) if it was old, \(p_j\) its tentative color, and \(q_j\) its exterior point color. The signed preparation has the following properties.
\begin{itemize}
\item All exterior endpoints belong to \(W\cup X_0\) and have \(q_j\in T\).
\item For \(j\in H_B\), the private root has released the bridge and takes the protected color of its exterior representative. That color is different from the old bridge color \(k_j\). No other edge there used \(k_j\). The two choices for port \(j\) are \(p_j\) and \(k_j\), even if the representative itself was the port and even if every inner color is occupied.
\item For \(j\in N_B\), the private root has received the bridge color \(q_j=k_j\). It released only the bridge. The port is unreleased and there is an untouched inner spare.
\item Each \(j\in U_B\) initially has an inner spare. A point of \(W\), a singleton, an old-pair end or a one-sided nonrequester has at most three incident inner edges. At most one port per station and per exterior endpoint was released. The chosen representatives are disjoint, and each fixed root uses at most one exterior representative. A tentatively protected port still has \(p_j=O_j\). A released port has \(O_j=q_j\).
\end{itemize}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[edge,lab,x=.98cm,y=.85cm]
 \node[draw,rounded corners,minimum width=1.37cm,minimum height=1.3cm] (A) at (-3,0) {\(B\)};
 \node[draw,rounded corners,minimum width=1.37cm,minimum height=1.3cm] (B) at (3,0) {\(B'\)};
 \node[vx,label=above:{\(u\)}] (u) at (0,1.0) {};
 \node[vx,label=below:{\(z\)}] (z) at (-.85,-.62) {};
 \node[vx,label=below:{\(z'\)}] (zp) at (.85,-.62) {};
 \draw (A.25)--(u)--(B.155);
 \draw (A.-22)--(z) (zp)--(B.202);
 \draw[densely dashed,line width=.9pt] (z)--node[above]{\(k\)}(zp);
\end{tikzpicture}
\caption{Two selected cliques may share the ordinary endpoint \(u\). The retained pair \(zz'\) supplies one edge of \(\mathcal P\). Each of \(z,z'\) has just its pictured port in the entire selected family. The dashed edge is the original protected bridge.}\label{fig:sharing}
\end{figure}

\smallskip\noindent\emph{Step~2. Prescribed release-free stations before signed preparation.}
Fix \emph{any} orientations of the retained pairs and \emph{any} stations \(f_B\). Move the selected vacancies to those stations and put
\[
 X^*=X_0\cup\{f_B:B\in\mathcal B\},\qquad D^*=G-(W\cup X^*).
\]
Give the four other points of each \(B\) the four different inner colors. All exterior neighbors of \(B\) lie in \(W\cup X_0\), so the unchanged coloring elsewhere extends to \(D^*\). Thus \(X^*\) has the original minimum cardinality. The groups on \(X_0\), and their contacts with \(W\), are fixed. For independent \(A\subseteq X_0\), exchanging its neighbors of any given color in \(D^*\) for \(A\) again proves the colorwise Hall inequalities. The representatives and the unique-neighbor rule~\eqref{eq:unique} now use only \(D^*\). At an old pair with at most one eligible exterior old incidence, split the target colors so that its end excludes that incidence's point label. When both ends are eligible, use the row construction of Lemma~\ref{lem:menus} on \(D^*\).

Delete the internal edges of the selected cliques and give every \(f_B\) an arbitrary inner point color. Each such site still contributes its actual point restriction to the white-edge problem. Its remaining neighbors all lie in \(W\cup X_0\). Lemmas~\ref{lem:prep} and~\ref{lem:online} and the ordering of Section~\ref{sec:ordering} therefore apply. At a stall the inequality \(3s+4t+2p\le2s+4t+2p\) forces every unfinished exterior old incidence to end at a different eligible blocked candidate in \(D^*\). Thus all terminals in the seed argument lie in \(D^*\) and its four-label and uniqueness assertions apply. No representative uses \(f_B\). The only other release in a retained pair joins two fixed roots. This gives one preparation for all cliques, with no release at a selected station and four distinct temporary inner point colors on its companions, each avoiding its two tentative port colors.

\claimhead{Step 3. Early station lemma} If \(h_B\le2\), one can select a station from the directed source alone that is safe for every compatible preparation. Write \(O_B=(O_j)_j\) for its original port colors. A station is safe for the early selection if every compatible prepared boundary with that station protected from release either already extends or has one of the following five menus.

A normal offer at \(j\) permits any \(t_j\in I\setminus\{p_j\}\). For every assignment of such offered colors covered by a menu, there must \emph{exist} choices on the private requesters, followed by clique point and edge colors, that realize the completion. The choice on \(j\in H_B\) is \(p_j\) or \(k_j\), and may depend on the entire assignment of normal offers. All undesignated normal ports keep their tentative colors.
\begin{enumerate}
\item[(i)] The private requester choices alone complete the clique.
\item[(ii)] Some normal port of tentatively inner color suffices alone for every allowed new inner color.
\item[(iii)] Two normal released ports \(j,\ell\) at distinct stations suffice as offers. For every \((t_j,t_\ell)\in(I\setminus\{p_j\})\times(I\setminus\{p_\ell\})\), some subset of these two changes and some private choices complete the clique. The two offered hues may be equal.
\item[(iv)] At least three distinct normal retained ports are each sufficient alone, for every allowed new inner color.
\item[(v)] One station has two normal retained ports of colors \(a,b\) whose exterior point colors are the other two protected colors. Each of the \(\binom82-1=27\) unordered pairs of distinct port colors different from \(\{a,b\}\) admits completion with private choices. Internal constraints see the unordered pair, while feasibility at each exterior endpoint is enforced separately.
\end{enumerate}
The finite selection tests the 3,560 refused signed seeds using the two tentative hues, the exterior point-hue set and the released port at each station. From \((O_B,H_B,k|_{H_B})\) alone, every source with \(h_B=0\) is safe at all five stations. Only two sources at \(h_B=1\) and 27 at \(h_B=2\) have a vulnerable station. Each of these 29 has a safe physical station. All identifications of equal station data participate in the test. Section~\ref{sec:census} describes the independent checks and the larger seed family used to certify the physical choice in Lean.

\claimhead{Simultaneous allocation in the first batch} Hold every tentative port of every later clique fixed. Set aside the cliques that already extend or use (i). Handle (iii) next by offering the actual spare at each of its two endpoints. Distinct released ports have distinct exterior endpoints across the family. Fix the private responses for this choice. Whenever an offer is used, the old inner hue becomes a spare there. Record one normal inner port in each remaining clique of type (ii), to be recolored at the end. Assign each remaining clique one applicable menu (iv) or (v).

For (v), draw an edge of a multigraph \(J\) between the exterior endpoints of the special station. The endpoints of a single clique are distinct, so \(J\) has no loops. For each (iv) clique take its sufficient singleton ports as a candidate class. At \(x\), all its \(J\)-incidences and candidate ports have different protected colors avoiding the point color \(q(x)\), hence together number at most three. A \emph{pure path} is a nonempty component of \(J\) that is a path. At its leaf \(x\) with neighbor \(y\), let \(a,b\) be the two tentative edge-end hues at \(x,y\). The four colors \(a,b,q(x),q(y)\) are distinct. A candidate at \(x\) has hue \(q(y)\) or \(b\). Moving a candidate of hue \(q(y)\) to inner frees \(q(y)\) for the incidence of \(xy\) at \(x\). The opposite incidence then cannot match it. Call the candidate of hue \(b\), if present, bad for that leaf.

Form the conflict graph \(F\) on candidates. Join two at the same exterior point, and join the bad candidates at opposite leaves of each pure path when both exist. Each vertex at a path leaf belongs to a local clique of order at most two, only one of whose members can be bad. Each new edge consequently joins two disjoint such cliques, neither incident with any other new edge. The components of \(F\) are cliques of order at most three and paths of order at most four.

\claimhead{An independent representative from each class}\label{step:chain}
For any nonempty set \(S\) of \(k\) candidate classes, take the induced graph on their union and its independence complex \(K_S\). A graph component consisting of an isolated vertex makes \(K_S\) a cone. A four-vertex path gives a contractible join factor because its independent pairs \(13,14,24\) form a path. In the remaining case every graph component has at most three vertices. Since the union contains at least \(3k\) vertices, there are \(m\ge k\) components. Their independence complexes are nonempty, and the complex of their disjoint union is their join. Over \(\mathbb F_2\) its augmented chain complex is the tensor product of the augmented complexes shifted by \(m-1\). Each factor has zero reduced homology in degree \(-1\), so the join has none below \(m-1\). In every case
\(\widetilde H_{|S|-2}(K_S;\mathbb F_2)=0\).

Set \(z_\varnothing=[\varnothing]\). Inductively choose an augmented \((|S|-1)\)-\emph{chain} \(z_S\) in \(K_S\) such that
\begin{equation}\label{eq:chain}
       \partial z_S=\sum_{i\in S}z_{S\setminus\{i\}} .
\end{equation}
The right side is a cycle over \(\mathbb F_2\) because every twice-deleted subset appears twice in its boundary. For a singleton the right side is the empty simplex in degree \(-1\). The vanishing just proved supplies the filling in every case. The map \(\lambda\) sending a vertex to its class induces an augmented chain map to the simplex on \(S\), with simplices having repeated names sent to zero. By induction the boundary of \(\lambda_\# z_S\) is the boundary of \([S]\). The target has a single generator in degree \(|S|-1\), and its boundary is nonzero, using the augmentation for a singleton. Thus \(\lambda_\# z_S=[S]\). For the full set of classes, some simplex in the support of \(z_S\) uses every name exactly once. This gives an independent transversal. If there are no classes use the empty transversal.

\claimhead{Assigning actual colors} Use the transversal to select one port per (iv) clique. At most one selected port meets any exterior point. On every pure path at least one leaf has no selected bad candidate. Direct the path toward such a leaf. Orient cycles of degree-two vertices cyclically. In a remaining component split at vertices of degree different from two and orient each resulting path toward a degree-three end, allowing a return to the same branch vertex. Responsibility for an edge is assigned to its head. A degree-two vertex is responsible for at most one edge.

At a degree-one or degree-two vertex with responsibility and no selected candidate, send its responsible incidence to an inner hue. A responsible leaf with a selected candidate has just freed the opposite point color by the good-leaf choice. At a degree-two point with a selected candidate the three movable protected hues comprise all of \(T\setminus\{q(x)\}\), so use the opposite point color on its responsible incidence. A degree-three vertex has no selected candidate. Use distinct opposite point colors on its responsible incidences as far as possible. All three opposite colors cannot coincide, since such a color would have to avoid \(q(x)\) and the three distinct tentative hues at \(x\). At most one duplicated target therefore needs an inner hue. Fill the remaining \(J\)-incidences injectively from their original protected hues and that of the selected candidate, if any. All other protected ports keep their colors. Each \(J\)-edge now has either one end of inner color and one protected end, or an end of the opposite point color. Both arrangements give distinct hues and change the original unordered pair in (v).

At a normal exterior point at most one tentatively protected port now needs an inner hue. Suppose its \(r\) recorded (ii) ports have old inner hues \(t_1,\ldots,t_r\), and let \(s\) be a true spare. For \(r>0\) assign \(t_2,\ldots,t_r,s\) to those ports in order and \(t_1\) to the optional additional port. For \(r=0\) that port can use \(s\). These replacements are distinct and each (ii) port changes hue. All normal offers now have actual colors. For each remaining clique choose the private responses guaranteed by its menu for precisely these colors. The requester ports are private over the whole family. This completes the first batch and preserves every late tentative port.

\claimhead{Step 4. Late coverage lemma} At a balanced source with \(h\ge3\), either a station excludes every compatible binary refusal or the source is one of 419 types with \((h,n)=(3,2)\). A directed source consists of \(O=(O_j)\), the half-edges \(H,N\), and their original bridge colors \(k\). For a balanced source (\(|h-n|\le1\)) with \(h\ge2\), test the following relaxation. Port \(j\) has two distinct options \(p_j,s_j\). On \(H\) require \(s_j=k_j\). On \(N\) require \(s_j\in I,\ q_j=k_j\) and no release. On \(U\) allow any alternative in \(T\cup I\) consistent with the exterior point color. Require the original matching saturation at the \emph{clique stations}, the release restrictions of Step~2 and four different inner labels on the stations other than \(f_B\), each avoiding its tentative pair. The chosen station itself is release-free. A station is marked if there exists such a compatible binary boundary at which \emph{every} legal choice of port colors refuses. Take the union of the marks under all identifications, including permutations of tied station data.

The reverse search starts from the 3,389 all-private binary-list refusals in the frozen census. It tests divisions into protected and inner palettes (862 compatible palette-decorated cases), choices of tentative and alternative colors, releases and completions of the four original matchings. Such a completion consists of four pairwise edge-disjoint protected matchings simultaneously saturating the original stations. Each possible vacancy and assignment of the four inner point colors is tested before the balanced roles are read off. The run records 72,452 signed histories, 19,649,348 balanced labeled role selections and 361,786 distinct vulnerable pointed orbits. Table~\ref{tab:late} counts the resulting directed sources with a nonzero five-bit mask.

\begin{table}[htbp]
\centering
\caption{Directed sources with at least one marked station. The columns count sources with the indicated number of vulnerable stations. A missing source has five safe stations.}\label{tab:late}
\smallskip
\begin{tabular}{rrrr}
\toprule
\(h\) & \(n\) & 1--4 vulnerable stations & 5 vulnerable stations \\
\midrule
\(2\) & \(1\) & \(3{,}580\) & \(675\) \\
\(2\) & \(2\) & \(13{,}295\) & \(426\) \\
\(2\) & \(3\) & \(19{,}311\) & \(0\) \\
\(3\) & \(2\) & \(22{,}815\) & \(\mathbf{419}\) \\
\(3\) & \(3\) & \(26{,}801\) & \(0\) \\
\(3\) & \(4\) & \(12{,}807\) & \(0\) \\
\(4\) & \(3\) & \(22{,}686\) & \(0\) \\
\(4\) & \(4\) & \(8{,}880\) & \(0\) \\
\(4\) & \(5\) & \(409\) & \(0\) \\
\(5\) & \(4\) & \(3{,}576\) & \(0\) \\
\(5\) & \(5\) & \(21\) & \(0\) \\
\midrule
\multicolumn{2}{r}{Total} & \(134{,}181\) & \(1{,}520\) \\
\bottomrule
\end{tabular}
\end{table}

Of the 1,520 all-marked sources, \(675+426=1,101\) have \(h=2\) and are covered by Step~3. For \(h\ge3\) the only all-marked sources are the 419 with \((h,n)=(3,2)\). These are vertices of degree five in the \emph{retained-pair multigraph} \(\mathcal P\). Forgetting directions gives 419 distinct unoriented sources. Transporting their marks through every palette, station and tied-port identification gives 539 transports on physically named representatives. Each of the 419 has exactly one forbidden triple among the ten possible incoming triples. The test records that triple and the mask of safe pairings of the five real half-edges and a sixth auxiliary half-edge.

\claimhead{Step 5. Orientation lemma and completion} The port multigraph admits a balanced orientation in which every late clique has an unmarked station. In each component of \(\mathcal P\) with odd-degree vertices, join each such vertex by one auxiliary edge to a common new vertex. The latter has even degree by the handshaking lemma. At each exceptional degree-five vertex choose a pair inside its forbidden triple, then pair off the other four half-edges arbitrarily. There are \(3\cdot3=9\) such pairings out of 15. This also works when two of the half-edges belong to one loop. Complete the pairings at every other vertex in any way. Alternating edge partners and local partners decomposes the edges into closed trails. Direct each trail cyclically, then discard the auxiliary edges.

Each local pair has one incoming and one outgoing half-edge. Thus \(h_B=n_B\) for even original degree and \(|h_B-n_B|=1\) for odd original degree. Both numbers are at most five because \(d_{\mathcal P}(B)\le10\). The paired members of a forbidden triple cannot both point inwards. Every late clique consequently has a safe station by Table~\ref{tab:late}, and every early clique has one by Step~3. Fix all these stations now. Apply Step~2 to prepare the exterior, then Step~3 to restore the early cliques, retaining the tentative ports of the late ones.

Restore the late cliques in any order. When \(B\) is reached, each of its ports still has tentative color \(p_j\) and exterior point color \(q_j\). At \(j\in H_B\) the private protected spare \(k_j\) is untouched. At \(j\in N_B\) the private inner spare is untouched. For \(j\in U_B\), temporarily remove just this port. The exterior point and at most five remaining incident edges occupy at most six colors, leaving \(p_j\) and at least one other available \(s_j\). The ten exterior endpoints of this \(B\) are distinct, so these individual alternatives can be used jointly without a conflict at an exterior point.

The original tentative colors, original matching saturation, release record and four inner point labels still witness the tests in Step~4. A failure for the ten current binary lists would mark the particular physical station chosen outside the mask. Hence the ports, five points and ten internal edges can be colored. Other selected cliques have no adjacency to \(B\), and each previously assigned or still-tentative port at a shared exterior point was respected when \(s_j\) was chosen. The induction over the late cliques proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If a counterexample exists, choose \(G\) with the fewest vertices. Lemma~\ref{lem:k5-structure} excludes six-cliques and supplies disjoint five-cliques with ten distinct degree-six exterior neighbors each. Apply Proposition~\ref{prop:mark} and minimize \((|X|,\Phi(X))\) as in Section~\ref{sec:roots}. If \(X\) has no two-contact root, it satisfies the at-most-one-contact conclusion of Lemma~\ref{lem:contact}. This is the only consequence of five-clique exclusion used by the representative, signed and seed arguments of Sections~\ref{sec:roots}--\ref{sec:menus}. Those arguments color \(G\). If there is a two-contact root, a maximal independent set of such roots is nonempty. Their vacancy cliques comprise the nonadjacent family of Proposition~\ref{prop:simultaneous}, which again colors \(G\). Both cases contradict the choice of \(G\).
\end{proof}

\section{Formal statement, certificates and independent checks}\label{sec:verify}
Let \(V\) be a finite type and \(G\) a Mathlib \artifact{SimpleGraph} on \(V\). The formal degree bound is \(|G.\mathrm{neighborSet}(v)|\le6\) for each vertex \(v\), using \artifact{Set.ncard} for cardinality. The conclusion of \artifact{DegreeSixIndependentGate.ordinary} supplies a vertex coloring \(p:V\to\mathrm{Fin}\,8\) and an edge coloring \(t:G.\mathrm{edgeSet}\to\mathrm{Fin}\,8\) satisfying
\[
\begin{aligned}
 G.\mathrm{Adj}(v,w)&\ \Longrightarrow\ p(v)\ne p(w),\\
 v\in e&\ \Longrightarrow\ p(v)\ne t(e),\\
 e\ne f,\quad v\in e,\quad v\in f&\ \Longrightarrow\ t(e)\ne t(f).
\end{aligned}
\]
A separately written proposition using these primitives agrees with the exported type by definitional equality (\artifact{rfl}). The full target and transcript are in \artifact{audit/kernel/ExactTarget.lean} and \artifact{audit/kernel/ordinary-type/receipt.txt}.

\subsection{How the proof reaches the public statement}\label{sec:proofmap}
The code uses strong induction on graph order. The five-clique branch splits on the marked deletion data. A prepared exterior gives a coloring directly, a repeated exterior neighbor gives a smaller graph, and a packed family of disjoint cliques gives the signed restoration problem. This graph-level split also handles intersecting vacancy cliques through a repeated exterior neighbor. Table~\ref{tab:proofmap} locates the assertions used in the composition.

\begin{table}[htbp]
\centering\small
\caption{From finite checks to the ordinary coloring theorem. Names in the second column are source files or declarations in the accompanying development.}\label{tab:proofmap}
\begin{tabularx}{\linewidth}{@{}p{.29\linewidth}X@{}}
\toprule
Mathematical input & Formal interface and scope\\
\midrule
No five-clique & \artifact{CliqueFreeInterface.lean} supplies \artifact{parallelCliqueFree} from the separately proved graph theorem.\\
Deletion and induction & \artifact{CliqueRecovery.lean} gives \artifact{cliqueReductionWithTables}, conditional on two finite inputs.\\
Early station & \artifact{EarlySemantics/SelectedMenus.lean} guarantees a menu at the preselected station for every compatible prepared state.\\
Late station & \artifact{LateActualCover.lean} gives \artifact{completeLateCovers}. Every physical failure at a station maps to a mark in the directed table.\\
General theorem & \artifact{GeneralTotalTheorem.lean} supplies both inputs and applies \artifact{assemble} to obtain \artifact{GeneralTotal.eight}. The ordinary vertex-and-edge formulation follows.\\
\bottomrule
\end{tabularx}
\end{table}

The coverage implication makes a station outside the mask sufficient. An exact count of frozen-exterior orbits or a converse asserting realizability of every relaxed mark requires its own evidence. The stronger six-clique extension and the exact census used in the human proof of Lemma~\ref{lem:k5-structure} are supported by the computations below. The endpoint also proves \artifact{GeneralTotal.minimalCliqueExclusion} for a hypothetical minimum counterexample and every \(k\ge5\), since a \(k\)-clique contains a five-clique. The sharpness examples and the use of prior theorems in Corollary~\ref{cor:all} were proved in Section~\ref{sec:intro}.

\subsection{Two proof exports}\label{sec:exports}
The source manifest pins Lean~4.35.0 and Mathlib revision \artifact{56a00585}. It gives the full commit identifier and lists 3,636 local modules and 232 upstream non-library modules, for a total of 3,868, together with 44 imported library names. The standalone \artifact{CliqueFreeFinal} replay covered 248 project modules. It has its own manifest and successful fresh-kernel receipt. These module counts describe intersecting proof closures. The non-library source scan found no \artifact{sorry} or \artifact{native_decide}. The axiom inventory for the main target is exactly \artifact{propext}, \artifact{Classical.choice}, and \artifact{Quot.sound}.

Both export manifests name the same four root declarations.
\begin{quote}\small
\artifact{DegreeSixIndependentGate.ordinary}\\
\artifact{GeneralTotal.eight}\\
\artifact{GeneralTotal.cliqueReduction}\\
\artifact{GeneralTotal.minimalCliqueExclusion}
\end{quote}
The separately inspected declaration \artifact{GeneralTotal.eightTotalColouring} gives a total-coloring object and has the same axiom inventory. A Lean \texttt{leanchecker -{}-fresh} receipt records replay of compiled declarations in a fresh Lean environment. Rust \artifact{nanoda_bin} provides an independent kernel implementation and consumes the proof export.

\begin{table}[htbp]
\centering\small
\caption{Receipts for the two identified builds, as available on 6 December 2026. The Lean column identifies the checked object. The Nanoda column concerns the exact uncompressed byte stream.}\label{tab:receipts}
\begin{tabularx}{\linewidth}{@{}p{.17\linewidth}rX p{.16\linewidth}@{}}
\toprule
Build & Export bytes & Lean record & Rust Nanoda\\
\midrule
First joined build & 801,456,572 & \artifact{ExactJoinedTarget} fresh replay passed. & Exit 0\\
Source rebuild & 801,458,924 & \emph{Portable export.} \texttt{-{}-from-export} passed in an empty environment (exit~0).\par\smallskip\emph{Source log.} Records elaboration of 3,636 modules and the target axioms. No final \texttt{-{}-fresh} verdict is recorded. & Exit 0\\
\bottomrule
\end{tabularx}
\end{table}

Seven compiled object digests differ between the manifests. The source rebuild produced the same ordinary theorem type. The rebuilt export was compared byte for byte with the input accepted by Nanoda. The Lean export receipt records the same byte count and SHA-256 digest. The raw exports and compressed archives can be identified by these SHA-256 digests.

\Needspace{7\baselineskip}
\begingroup\small
\noindent First joined build, \artifact{certificates/general-eight-proof.ndjson.gz}\\
\textit{Raw}\quad\texttt{391a40e1cacf100424197e282ce680366b7b7d47b5739a5901c0cf8473297e28}\\
\textit{Gzip}\quad\texttt{3f99a45d64305c8f19fcb5376f80cccb678f12b036b2357bff175742f39b1c7e}\\[.4em]
\noindent Source rebuild, \artifact{certificates/general-eight-final.ndjson.gz}\\
\textit{Raw}\quad\texttt{1b0e34136a478ee854a459a81a2123072f6f8789c24b0315666e6c06520bc885}\\
\textit{Gzip}\quad\texttt{d1eae368ee06d4d462436c88816d9850d58b3c798e963bd94014c06b3a9f25f3}
\endgroup

All receipts are under \artifact{audit/kernel/}. The first build is recorded in \artifact{general-eight-joined.log} and \artifact{general-eight-nanoda.log}. The following files identify the checks on the source rebuild.
\begin{flushleft}\small
\artifact{general-eight-source-export.log}\quad source manifest and archive\\
\artifact{source-export-byte-comparison.log}\quad identity of the two byte streams\\
\artifact{updated-source-nanoda.log}\quad independent kernel acceptance\\
\artifact{general-eight-source-kernel.log}\quad source elaboration and target axioms\\
\artifact{general-eight-portable-lean.log}\quad empty-environment export replay, exit 0
\end{flushleft}
The respective compressed sizes for the first build and the rebuild are 167,822,871 and 167,817,208 bytes.

\subsection{Finite censuses and reproducibility}\label{sec:census}
\claimhead{Six-clique lists} The 187 internal-coloring witnesses of Lemma~\ref{lem:ksix} concern prescribed point colors. For the joint exterior-list check, distinguish one port, normalize two available colors there and fix valid choices at the other five. A shared endpoint of multiplicity \(r\) retains at least two options at the distinguished port after at most \(r-1\) others are assigned. The 5,461,512 multisets of the other five rows have no failure. These are projections covering 30,425,816,005 actual list-boundary orbits over zero through six occupied ports. Orbit counts by exterior multiplicity also follow from two Burnside counts.

\claimhead{Five-clique lists} First assign the ports legally, then record at each station its pair of tentative hues and the extra exclusions imposed on its point by exterior point colors. When some station has at most one port the padded fixed-port test always succeeds. For full stations the fixed atlas, closed under deletion of redundant point exclusions, has 1,018 effective failure seeds. To reconstruct exact lists, partition the named ports of a seed into exterior endpoints of common point color, with distinct incident tentative hues and at most one port per station. Each endpoint list contains its incident tentative hues, excludes its point hue and contains at least one more hue. Try all such groups, all additional admissible hues, and all proper port assignments on the completed partition. An extension found with a list restricted to tentative colors remains an extension after that list is enlarged. One symmetric fixed seed has a direct rigidity test when it is the only projection, and a second projection, if present, is included in the other branches. Thus a refusing exact boundary projects to a tested seed and survives every successful-assignment pruning test. The independently audited orbit list is \artifact{classification/genuine-k5-orbits.txt}. The shared-endpoint star and the 225,200 eligible low-degree positions have a separate receipt in \artifact{certificates/k5-induction-stars.txt}.

\claimhead{Early and late selections} For the 3,560 original signed seeds the two early enumerators agree on 297 profiles, 24 count cells, 669 obstruction keys and the 29 exceptional early station choices. The kernel proof uses a parity relaxation. Each protected matching saturates five stations, so its number of exterior incidences is odd. From 13,199 surviving labeled assignments the proof obtains 3,613 normalized shapes, including 53 beyond the original seeds. It checks the selected station, including the default choice on the extra shapes. In the late calculation the production enumerator and two independently implemented reconstructions use the common binary refusal data. They agree on every key and mask in Table~\ref{tab:late}. The separate transport checks test all ten incoming triples at each exceptional source and yield its nine safe local pairings. The 17-stage mixed-network suite includes the early, late and pairing checks.

\claimhead{Reproduction} Paths here are relative to the research source tree. With Python~3.10 or later and a C++20 compiler, \texttt{python3 -B verify.py} runs the underlying boundary and reduction checks. Use \texttt{python3 -B mixed/replay.py} for the mixed-network checks. Its final line is \emph{All mixed-network replay stages passed}. The directed masks are in \artifact{mixed/root/sequential-types.tsv} and the physical pairings in \artifact{mixed/review/pairing-certificates.tsv}. The source inventory is \artifact{audit/kernel/frozen-source-closure.txt}. For an archived proof, decompress the named gzip file and compare its SHA-256 with the raw entry above. The verifier \artifact{audit/kernel/check_export.py} accepts an archive, an expected raw digest and named declarations. It reports the axiom inventory and the Nanoda exit status. The earlier manuscript and computational archive have a separate version record~\cite{initial}.

As an experimental check, 48 colorings on 16 test hosts were independently validated against 29,907 vertex--vertex, 94,551 edge--edge and 59,814 vertex--edge inequalities. These sum to 184,272 local constraints. The universal assertion in Theorem~\ref{thm:main} is certified by the proof target above.

\phantomsection
\addcontentsline{toc}{section}{Author contributions and use of AI}
\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the project, established the marked-rotation and clique-reduction framework from~\cite{four,projective}, guided the resolution of the key bottlenecks---including the coordination of five-cliques with shared exterior endpoints and exhausted inner spares---and directed the verification and finalization of the manuscript. Qian Peng is the corresponding author. Codex assisted in developing the proof details, finite enumerations, and Lean~4 formalizations, and in checking the exposition against the verification receipts. Google Gemini assisted with drafting and revising the manuscript. Both authors reviewed the final text and take full responsibility for the work.

\phantomsection

\end{document}